\documentclass[11pt,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,mathrsfs}
\usepackage[letterpaper,textwidth=5.82in,textheight=8.83in,footskip=28pt,centering]{geometry}
\usepackage{microtype,needspace}
\usepackage[unicode,colorlinks,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdfauthor={Rui Lv},pdftitle={Real-Coded Diagrams and Common \unichar{931}\unichar{8322} Truths in Models of Determinacy}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\newcommand{\ZF}{\mathsf{ZF}}
\newcommand{\ZFC}{\mathsf{ZFC}}
\newcommand{\DC}{\mathsf{DC}}
\newcommand{\AD}{\mathsf{AD}}
\newcommand{\ADR}{\mathsf{AD}_{\mathbb R}}
\newcommand{\TD}{T_{\mathrm D}}
\newcommand{\Pow}{\mathcal P}
\newcommand{\HS}{\mathrm{HS}}
\DeclareMathOperator{\HOD}{HOD}
\DeclareMathOperator{\OD}{OD}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Ord}{Ord}
\DeclareMathOperator{\Fn}{Fn}
\begin{document}
\begingroup\bibliofont\fontencoding{OT1}\selectfont\endgroup
\title[Real-coded diagrams and common $\Sigma_2$ truths]{Real-Coded Diagrams and Common $\Sigma_2$ Truths\\in Models of Determinacy}
\author{Rui Lv}
\address{College of Science, Xihua University}
\email{lvr@xhu.edu.cn}
\begin{abstract}
For inner models of $\mathsf{ZF}+\mathsf{DC}+\mathsf{AD}$ definable
from set parameters, we show that restricting to real-coded diagrams
of indiscernibles can strictly enlarge the common parameter-free
$\Sigma_2$ theory.
Assume there is a transitive set model of $\mathsf{ZF}+\mathsf{DC}$
with determinacy for games with real moves and with $\Theta$
regular in its $\mathrm{HOD}$.
Given the required successive set generics, we realize this separation
in a transitive model of $\mathsf{ZFC}$ with a proper class of Woodin
cardinals and a nonempty family of such diagrams.
We construct a class model definable without parameters that refutes
a sentence about ordinal-indexed families of pairs.
Yet every real-coded diagram interpretation satisfies this sentence.
We also prove that no system of diagram tables presents this
countermodel, even without real coding and with auxiliary labels
from an arbitrary fixed set.
\end{abstract}

\maketitle
\section{The descent question}\label{sec:intro}

Suppose a parameter-free $\Sigma_2$ sentence fails in a
definable transitive class model of $\ZF+\DC+\AD$ containing
all ordinals. Can we find a counterexample to the same sentence
among the models obtained from real-coded diagrams of
indiscernibles? We call this passage to a diagram
\emph{counterexample descent}. We construct a relative counterexample to descent using a
single sentence about families of pairs.

Work in an ambient universe of $\ZFC$. Put
$\TD=\ZF+\DC+\AD$, where $\AD$ concerns games on the integers.
Let $\mathcal A$ denote the family of transitive proper classes
containing all ordinals, definable in the ambient universe from
set parameters and satisfying $\TD$.

In a real-coded diagram for $\TD$, a real records a table for
each finite number of positions
\cite[Definition~3.1]{Spectra}. The table gives truth values
for formulas whose parameters are named by entries called
\emph{addresses}. If an existential formula holds, an address
in that same table names a witness. Thus finding a witness
requires no extra positions. The tables agree under increasing
relabelings, so we can use them on finite subsets of $\Ord$.
Under the full conditions of Definition~\ref{def:diagram},
each diagram defines a class in $\mathcal A$
\cite[Theorem~3.2]{Spectra}. Let $\mathcal G$ be the family
of these interpretations.

For either family $\mathcal F$, let $C(\mathcal F)$ consist of
the parameter-free $\Sigma_2$ sentences in the language of
membership that hold in every member of $\mathcal F$. We take these sentences
in prenex form with a bounded matrix. We reason by relativization
for each fixed class definition and each standard sentence.
Since $\mathcal G\subseteq\mathcal A$, we have
$C(\mathcal A)\subseteq C(\mathcal G)$. Equality would mean that
whenever a sentence in this fragment fails in a member of
$\mathcal A$, it fails in some member of $\mathcal G$. The
diagram could depend on the sentence.

There is a positive result for classes $Z\in\mathcal A$ whose
domains have a $\Sigma_1$ definition in the ambient universe
from a set parameter. If there are arbitrarily large measurable
cardinals, a single diagram agrees with $Z$ on the whole fragment
\cite[Proposition~10.2]{Spectra}. The key step is to reflect a
counterexample together with evidence of its membership in $Z$
(Section~\ref{sec:positive}). If we drop the restriction on
the definition of $Z$, can we still obtain descent one sentence
at a time?

\subsection{The separating sentence}
Let $\vec A=(A_i:i\in I)$ be a family of two-element sets
indexed by an ordinal $I$. A choice function picks one element
of each $A_i$. We allow the choice to vary with time. For each
pair we specify a nonempty set of possible sequences of choices.
Any two sequences for that pair must agree from some point on.
How long must the sequences be before such an assignment exists?

\begin{definition}\label{def:E}
Write $E(\vec A,\theta,B)$ if $\vec A$ is such a family,
$\theta$ is a nonzero limit ordinal, and $B$ is a function on
$I$ such that for every $i\in I$, $B(i)$ is a nonempty set of
functions from $\theta$ to $A_i$ satisfying
\[
 \forall h,h'\in B(i)\ \exists t_0<\theta\
       \forall t\in[t_0,\theta)\quad h(t)=h'(t).
\]
We call $B$ a \emph{solution of length $\theta$}. A \emph{base}
is an uncountable regular cardinal $\rho$ such that for no
$\alpha<\rho$ does a subset of $V_\alpha$ map onto $\rho$.
\end{definition}

A choice function gives a solution of length $\omega$ by
assigning to each index the singleton containing the corresponding
constant function. Conversely, evaluating at zero need not give
a choice function. Different members of $B(i)$ may disagree
there, and the solution supplies no distinguished representative
of each $B(i)$.

We ask whether there is a single base $\rho$ with the following
property. Whenever a family in $V_\rho$ has a solution, it has
one whose length and assignment both belong to $V_\rho$. The
new solution may differ from the original one. In symbols,
\begin{equation}\label{eq:psi}
\begin{split}
 \Psi_E:\quad \exists\rho\ \big[&\rho\text{ is a base and }
             \ \forall\vec A\in V_\rho\\
 &\big((\exists\theta,B\ E(\vec A,\theta,B))
    \ \longrightarrow\
       \exists\theta',B'\in V_\rho\ E(\vec A,\theta',B')\big)\big].
\end{split}
\end{equation}
All ranks and functions in \eqref{eq:psi} are internal to the
model. To see that the sentence has a parameter-free $\Sigma_2$
form, first note that $E$ is bounded. In the usual coding of a
function by its graph, the sets in each ordered pair bound its
two components. The first components of $\vec A$ form an ordinal
if they are ordinals and are closed downwards. Matching first
components in both directions tests whether $B$ has the same
domain. For each $h\in B(i)$ we can check totality and range
using only $\theta$, the graph of $h$ and $A_i$. The bound
$t_0$ in the agreement condition ranges over $\theta$.

The existential block supplies $\rho$, the least nonzero limit
ordinal $\omega$, and a proposed hierarchy through $V_\rho$.
Bounded formulas check that $\rho$ is a limit ordinal above
$\omega$ and that the hierarchy is a function on $\rho+1$.
They also check the empty initial level, unions at limits and
the inclusion of each successor level in the power set of its
predecessor. A universal set variable tests that no subset
was omitted. The same universal block rules out short cofinal
maps and the surjections forbidden at a base. The cofinality
test also rules out bijections with smaller ordinals. Finally,
the block ranges over all proposed solutions $\theta,B$.
For each family in the last level the responding witnesses
$\theta',B'$ are bounded by that level, leaving a bounded matrix.

To compare witnesses across interpretations, we follow
\cite[Section~7.2]{Witnesses} and fix the prenex form above.
A witness consists of the entire existential tuple. Thus two
interpretations $X,Y\in\mathcal G$ sharing a witness must agree
on the hierarchy as well as on $\rho$ and $\omega$. Since
$\rho>\omega$, the entry at $\omega+1$ gives
$V_{\omega+1}^X=V_{\omega+1}^Y$. In particular they have the same
subsets of $\omega$, hence the same reals by a fixed coding of
graphs. Interpretations with different reals therefore cannot
share a witness in this format. The next theorem gives a witness
in each interpretation separately.

\begin{mainthm}\label{thm:A}
For every $Y\in\mathcal G$ there is a base $\rho$ in $Y$ such
that $V_\rho^Y\prec Y$. In particular, $Y\models\Psi_E$.
\end{mainthm}

Theorem~\ref{thm:A} is a direct application of the table rules
and the shift of \cite[Lemma~2.3]{Embeddings}. At the supremum
of the first $\omega$ distinguished ordinals, the same-table
witnesses give elementarity. The shift fixes the rank segment
pointwise and moves its height. This rules out the maps that
would prevent the height from being a base
(Section~\ref{sec:diagrams}).

Our main result shows that the inclusion
$C(\mathcal A)\subseteq C(\mathcal G)$ can be strict. Its
hypotheses involve $\ADR$, determinacy for games with real
moves, and $\Theta$, the supremum of the ordinals onto which
the reals map.

\begin{mainthm}[Relative separation]\label{thm:B}
Let $N$ be a transitive set model of $\ZF+\DC+\ADR$ such that
$\Theta^N$ is regular in $\HOD^N$. Suppose the metatheory allows
the successive set generics in
Sections~\ref{sec:ground}--\ref{sec:coding}, as it does when
$N$ is countable.

Then there is a transitive model $W$ of $\ZFC$ with a proper
class of Woodin cardinals. In $W$, the family $\mathcal G$ is
nonempty and some $X\in\mathcal A$ is definable without parameters
and satisfies $\neg\Psi_E$. Consequently, in $W$,
\[
            C(\mathcal A)\subsetneq C(\mathcal G),\qquad
            \Psi_E\in C(\mathcal G)\setminus C(\mathcal A).
\]
\end{mainthm}

Thus even a diagram chosen for the single sentence $\Psi_E$
cannot reproduce its failure in $X$. The positive result above
still applies in $W$, which has arbitrarily large measurables
\cite[Exercise~26.10]{Kan}. Hence the domain of $X$ has no $\Sigma_1$ definition in $W$,
even with a set parameter. Theorem~\ref{thm:B} constructs one such $W$
from $N$. It makes no assertion that every universe with a
proper class of Woodin cardinals supplies such an $N$.

\subsection{Why the counterexample is missed}
In a rank segment, a proposed witness $u$ to a sentence
$\exists u\,\forall v\,D(u,v)$ may pass every test simply because
the counterexamples $v$ are missing. For instance, suppose a
family below $\rho$ first admits a solution of length
$\beta>\rho+\omega$. In $V_{\rho+\omega}$ the implication in
\eqref{eq:psi} for that family is vacuously true. In the full
model the same family disqualifies $\rho$.

To defeat all bases in one class, we first arrange two models
(Section~\ref{sec:ground}). The smaller one satisfies determinacy
and dependent choice. The larger one satisfies choice and lets
us estimate the sizes of the forcing notions. We take a single
symmetric extension of the smaller model
(Section~\ref{sec:delay} and Appendix~\ref{app:sym}).

For each interval of possible bases we construct a family of
pairs whose rank is below every base in the interval. In each
row we add a binary sequence of length above the interval.
Its bits select members of the pair in that row. We allow the
bits to be flipped on any bounded set of positions belonging to
$\HOD^N$. Assigning to each row the set of all resulting
sequences of choices gives a solution.
The difficulty is to rule out \emph{every} shorter solution.
In a suitably chosen row of a proposed short solution, take one
function and label the two sides of the pair. We find a name
for the tail of the resulting sequence of labels. Exchanging the sides fixes this name and hence preserves the
labels on the tail, but it reverses the choices they denote.
The two functions in the same row thus disagree throughout that
tail, contrary to
eventual agreement (Proposition~\ref{prop:delay}).
The first inaccessible limit of Woodin cardinals above a fixed
bound ensures that the intervals cover all candidate bases.

The resulting countermodel has the height of the universe we
want to construct. We therefore encode its rank segments in the
continuum function before truncating the universe. For the
general coding method, compare Reitz \cite{Reitz}.
Section~\ref{sec:coding} uses Woodin cardinals as starting points
for reading the codes. The preservation arguments in
Appendix~\ref{app:local} let us recognize these points after
forcing. Reading at unboundedly many of them removes the need
to name the initial bound. Section~\ref{sec:obstruction} asks
whether tables with a fixed set of labels can present this
same class, whether a single $\Sigma_1$ formula with a fixed
parameter can uniquely specify each rank segment from its
height, and whether an ordinary diagram in a set-forcing
extension can recover all the old segments.

\section{Diagrams and reflection}\label{sec:diagrams}

A real can encode the truth values of formulas at finite tuples
of distinguished ordinals. For reflection, the key point is that
whenever an existential formula holds, we can find a witness
without introducing new positions in the tuple.

\subsection{The tables}
We recall the diagrams of \cite[Definition~3.1 and Theorem~3.2]{Spectra}
for the theory $\TD$. The rule for moving the tail of an address
serves two purposes. It lets us decode the diagram using set-sized
relations, and it identifies the rank segment in
Proposition~\ref{prop:base}. For the classical
construction from indiscernibles and Silver's remarkable characters,
compare \cite[Section~8H]{Mos}.

On the order $n=\{0,\ldots,n-1\}$ the addresses are
\[
 c_i\quad(i<n),\qquad u_{s,m}\quad(s\subseteq n,\ m<\omega).
\]
Their supports are $\{i\}$ and $s$, respectively. Increasing injections relabel the positions and leave $m$
unchanged. We fix a recursive coding by which a single real
specifies a table for each $n$. For each formula in the language
of membership and each assignment of addresses to its free
variables, the table records a truth value. Even the table for $n=0$ has addresses,
namely the $u_{\varnothing,m}$.

\begin{definition}\label{def:diagram}
A \emph{diagram} is such a code satisfying the following requirements.
\begin{enumerate}
\item Equality is an equivalence relation and membership respects it.
Answers obey substitution and the compositional rules for truth.
In particular an existential answer is positive exactly when an
address \emph{in the same table} witnesses it. Each axiom of $\TD$
holds, and increasing injections preserve all answers.
\item The $c_i$ are strictly increasing ordinals. If $i$ follows the
entire support of $v$, then $\rank(v)<c_i$. Whenever
$\rank(v)<c_i$, replacing the positions of $v$ strictly after $i$
by any increasing tuple of the same length after $i$ leaves $v$
unchanged modulo table equality. Test this in a table containing
both tuples, allowing overlap. Rank and ordinal comparisons here are
answers to fixed formulas.
\item On every well-order of a subset of $\omega$ there is no
infinite descending membership sequence of addresses. To compare
finitely many addresses on an arbitrary order, send the union of
their supports in order onto a finite ordinal and consult its table.
\end{enumerate}
\end{definition}

For instance, if $u_{\{0,2\},m}$ has rank below $c_1$, it equals
$u_{\{0,3\},m}$ in the table on four positions. The inequality
does not license moving position $0$.

\begin{lemma}[Decoding]\label{lem:decode}
Each diagram $b$ defines, with parameter $b$, a transitive class
$Y_b$ containing every ordinal. Its elements are the values of
addresses on the ordinals. For each formula, satisfaction at these
values agrees with the table on the joint support. In particular
$Y_b\models\TD$, and its sentences are read in the table for $n=0$.
\end{lemma}

\begin{proof}
Apply \cite[Theorem~3.2 and its proof]{Spectra} with $T=\TD$.
We explain why the same construction interprets formulas with
parameters even when the auxiliary labels range over an arbitrary
set, as needed in
Corollary~\ref{cor:obstruction}.

Fix an ordinal $i$. Consider the set of addresses on $i+\omega$
whose rank in the tables is below $c_i$. Every address of rank
below $c_i$ has a representative in this set. Indeed, clause~2
lets us move its finitely many positions above $i$ to the first
available positions after $i$.
The quotient of these low addresses by table equality is
well-founded. Otherwise, working in the ambient universe of $\ZFC$, choose
representatives for the terms of a descending sequence. The union
of their supports is countable. Transporting its order to a
subset of $\omega$ gives a descent forbidden by clause~3.
The quotient is extensional since a distinguishing member in
the joint table is again low. For $i<j$ the natural inclusion
of quotients has predecessor-closed image: any predecessor
still has rank below $c_i$ and can be moved back. Thus their
transitive collapses agree on common addresses.

Every address is covered by taking $i$ beyond its support.
In the definable union of the collapses the atomic readings
therefore agree with the tables. For the existential step of
induction on formulas, a witness using extra positions gives
a positive answer on the enlarged support and hence on the
original support by invariance. Conversely, a positive answer
already supplies a witness there, even for the empty support.
The values $d_i$ of $c_i$ are strictly increasing ordinals,
so $d_i\ge i$ and transitivity gives all ordinals.
\end{proof}

Every increasing class map on the positions induces an elementary
map from $Y_b$ to itself. Indeed, relabeling preserves equality
and all formula values on finite supports. The induced map may
move an element of $Y_b$ even though it preserves all formulas.
Clause~2 of Definition~\ref{def:diagram} tells us when moving a
tail fixes the element itself.

\subsection{The first limit of distinguished ordinals}
We use the shift of \cite[Lemma~2.3]{Embeddings} at the limits
$\omega$ and $\omega+\omega$.
Moving the supremum while fixing every set of lower rank rules
out both short cofinal maps and surjections from subsets of lower
ranks in the interpretation, as required in Definition~\ref{def:E}.

\begin{proposition}\label{prop:base}
For any diagram $b$, let $Y=Y_b$ and
$\rho=\sup_{n<\omega}d_n$. Then $V_\rho^Y\prec Y$ and $\rho$ is
a base in $Y$.
\end{proposition}

\begin{proof}
For an address supported in $\omega$, choose $n<\omega$ above
its finite support. Its value has rank below $d_n$, hence below
$\rho$. Conversely, given a value of rank below $\rho$, choose
$n<\omega$ with $d_n$ above that rank. Clause~2 lets us move
the positions of its address beyond $n$ into the next finitely
many positions without changing the value.
Ranks computed in the transitive class $Y$ are the actual ranks.
Thus the values on $\omega$ exhaust $V_\rho^Y$. If an existential formula with
parameters in $V_\rho^Y$ holds in $Y$, the table on the joint
support of their addresses in $\omega$ supplies a witness there.
Its value lies in $V_\rho^Y$, which proves elementarity.

Write $e_\lambda=\sup_{i<\lambda}d_i$ for nonzero limit $\lambda$.
With $T=\TD$ our tables satisfy the conditions of
\cite[Section~2.2]{Embeddings}. By \cite[Lemma~2.3]{Embeddings},
the shift fixing the finite positions and sending $\omega+\xi$ to
$\omega+\omega+\xi$ induces an elementary $j:Y\to Y$ fixing
$V_\rho^Y$ pointwise, with
\[
      j(\rho)=j(e_\omega)=e_{\omega+\omega}>d_\omega\ge\rho.
\]
We form these suprema outside $Y$. We do not need the sequence
of distinguished ordinals to belong to $Y$.

The ordinal $\rho$ exceeds $\omega$, since $\omega$ has an
empty-support address. If a function in $Y$ from some $\nu<\rho$
were cofinal in $\rho$, its image under $j$ would have the same
domain and the same values, yet be cofinal in $j(\rho)$. This
also rules out a bijection from a smaller ordinal. If
$D\subseteq V_\alpha^Y$ belongs to $Y$ and $\alpha<\rho$, then
$\rank(D)\le\alpha<\rho$, so $j$ fixes both $D$ and
every member of $D$. The same argument rules
out a surjection in $Y$ from $D$ onto $\rho$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Take the base $\rho$ of Proposition~\ref{prop:base} in the
interpretation $Y$. If $\vec A\in V_\rho^Y$ has a solution in
$Y$, elementarity gives $\theta,B\in V_\rho^Y$ satisfying
$E(\vec A,\theta,B)$ there. By bounded absoluteness, $E(\vec A,\theta,B)$ holds in $Y$
for the same $\theta$ and $B$.
\end{proof}

\section{When counterexamples descend}\label{sec:positive}

Cutting a class in $\mathcal A$ at an inaccessible cardinal
of the ambient universe gives a set model of $\TD$. If the height is measurable
in the ambient universe, a diagram can reproduce the theory of
that segment. To recover the $\Sigma_2$ theory of the original
class, we must also control which counterexamples survive the cut.

\begin{lemma}\label{lem:rank}
Let $Z$ be a transitive model of $\TD$ and let $\kappa$ be an
inaccessible cardinal of the ambient universe belonging to $Z$.
Then $V_\kappa^Z\models\TD$ and $\kappa$ is a base in $Z$.
\end{lemma}

\begin{proof}
Put $B=V_\kappa^Z$. In $Z$ use satisfaction for the set $B$ to
perform separation and to collect the image of a set under any
function definable over $B$. For each $\alpha<\kappa$ we have
$V_\alpha^Z\subseteq V_\alpha$ and $|V_\alpha|<\kappa$ in the
ambient universe by inaccessibility. Thus the domain has size
less than $\kappa$ there, and regularity bounds the ranks in
the image below $\kappa$. This gives replacement in $B$. The relative
power sets are complete and the other axioms of $\ZF$ follow from
the rank construction. A sequence supplied by $\DC$ on a set in
$B$ still has rank below $\kappa$. Payoffs, plays and strategies
for integer games are the same in $Z$ and $B$. Finally, a short
cofinal map or a surjection from a subset of a lower rank would
contradict external inaccessibility.
\end{proof}

We recall the case $T=\TD$ of \cite[Proposition~3.5]{Spectra}.
In the proof of Theorem~\ref{thm:B} we use this result to obtain
a diagram in $W$ from a single rank segment of the countermodel.

\begin{lemma}\label{lem:supply}
If $B$ is a transitive set model of $\TD$ of ordinal height
$\kappa$ and $\kappa$ is measurable in the ambient universe,
then some diagram has the same parameter-free first-order theory
as $B$.
\end{lemma}

\begin{proof}
Apply \cite[Proposition~3.5]{Spectra} with $P=B$ and $T=\TD$.
The measurability required there is that of the ordinal height
of $P$ in the ambient universe. The good code supplied by the
first assertion is a diagram in the sense of
Definition~\ref{def:diagram}, and its interpretation agrees with
$B$ on all parameter-free sentences.
\end{proof}

For a fixed definition of $Z$, write $t_Z$ for the set of codes of
true parameter-free $\Sigma_2$ sentences in the form
$\exists u\,\forall v\,D_e(u,v)$ with bounded matrix. Finite tuples
can be packed into sets. To define satisfaction uniformly for this fragment, restrict
the two outer quantifiers to $Z$ and evaluate the bounded matrix
in a transitive set containing the arguments.

\begin{proposition}[{\cite[Proposition~10.2]{Spectra}}]\label{prop:positive}
Suppose there are arbitrarily large measurable cardinals. If
$Z\in\mathcal A$ has a $\Sigma_1$ definition from a set parameter
in the ambient universe, some diagram $b$ satisfies $t_{Y_b}=t_Z$.
\end{proposition}

\begin{proof}
The assertion follows from \cite[Proposition~10.2]{Spectra}
with $X=Z$. We isolate the reflection step of that proof for
Section~\ref{sec:obstruction}. Write $x\in Z$ as $\exists w\,\vartheta(x,w,a)$ with $\vartheta$
bounded. For every inaccessible $\kappa>\rank(a)$ we have
\begin{equation}\label{eq:low}
                         V_\kappa^Z\prec_{\Sigma_1}Z.
\end{equation}
Indeed, take $u\in V_\kappa^Z$ and a bounded formula $\delta$.
If $Z\models\exists v\,\delta(u,v)$, the ambient universe satisfies
\[
             \exists v,w\;(\vartheta(v,w,a)\land\delta(u,v)).
\]
Fix such $v$ and $w$. In a sufficiently high rank segment, choose
an elementary substructure of size less than $\kappa$ containing
$v$, $w$ and every member of the transitive closure of $\{u,a\}$. This is
possible because $\kappa$ is inaccessible. By regularity its
transitive collapse belongs to $V_\kappa$. The collapse map fixes
$u$ and $a$. Write $\bar v,\bar w$ for the images of $v,w$.
By bounded absoluteness, $\vartheta(\bar v,\bar w,a)$ and
$\delta(u,\bar v)$ hold in the ambient universe. Thus $\bar w$
certifies that $\bar v\in Z$, although $\bar w$ itself need not
belong to $Z$. It follows that $\bar v\in V_\kappa^Z$, where it
witnesses $\exists v\,\delta(u,v)$. The converse follows by bounded
absoluteness.

To see the role of \eqref{eq:low}, apply it to $\neg D_e$.
If $u\in V_\kappa^Z$ and some $v\in Z$ refutes $D_e(u,v)$,
then some $v'\in V_\kappa^Z$ refutes $D_e(u,v')$. Hence every
witness to the $\Sigma_2$ sentence in $V_\kappa^Z$ is still a
witness in $Z$, so $t_{V_\kappa^Z}\subseteq t_Z$. For the reverse inclusion the
cited proof takes one measurable $\kappa$ above $\rank(a)$ and
all the least witness ranks for $e\in t_Z$. These ranks form
a set by the uniform predicate above. Lemmas~\ref{lem:rank}
and~\ref{lem:supply} then apply to that same segment.
\end{proof}

For the application of \eqref{eq:low} in
Section~\ref{sec:obstruction}, a single inaccessible above the
rank of the parameter suffices. In the model of Theorem~\ref{thm:B},
the counterexample fails \eqref{eq:low} at every inaccessible of
$W$. To refute $\Psi_E$ we need the same bounded relation $E$ to
exhibit a failure at every base of the countermodel.

\section{A small extension with choice}\label{sec:ground}

We now change universes. Start with the transitive model $N$ of
Theorem~\ref{thm:B}. Put
\[
 R=(\omega^\omega)^N,\qquad H=\HOD^N,\qquad
 M=\{x\in N:\operatorname{tc}(\{x\})\subseteq
                 \textstyle\bigcup_{z\in R}\OD_z^N\}.
\]
Here $\OD_z$ denotes definability from ordinals and $z$.
Different members of the transitive closure may use different
real parameters. As usual, $H$ is an
inner model of $\ZFC$ in $N$, with choice given by least ordinal
definition codes. Since a definition may ignore its real parameter,
$H\subseteq M$. We shall arrange
\[
                     H\subseteq M\subseteq H[g]
\]
with $g$ generic for a small forcing in $H$. We use choice in
$H[g]$ to estimate products. We build the symmetric model over
$M$, where determinacy holds. The enumeration of $R$ used to
obtain $g$ will stay outside the symmetric model.

\subsection{A bound for the forcing}
We index the finite powers used for the Vop\v enka algebras
of \cite[Definition~2.8]{IT}, taking $\gamma=\omega$ and no
additional parameter. We retain the arity of each entry and
include arity zero.

Use ordinal definition codes consisting of a rank, a formula and a
finite list of ordinals. A code is evaluated by unique definition
over the indicated rank with the specified parameters. Reflection
gives all ordinal definitions in this way. Order the codes by a
definable well-order with set initial segments. Work in $N$ and
enumerate by least code, without repetitions,
\begin{equation}\label{eq:e}
 e:\chi\longrightarrow
 \{(n,B):n<\omega,\ \varnothing\ne B\subseteq R^n,\ B\in\OD\}.
\end{equation}
The enumeration is ordinal definable. Its entries are ordinal
definable, and each tuple in an entry can itself be coded by a real.
Thus $e\in M$ and $e$ injects $\chi$ into $V_{\omega+\omega}^M$.
We need only the ordinal indices and certain relations on them
in $H$, not $e$ itself.

\begin{lemma}\label{lem:bound}
We have $\chi<\Theta^N$, and in $H$ there is a least inaccessible
$\Lambda>\chi$ which is a limit of Woodin cardinals.
\end{lemma}

\begin{proof}
For $Y\in N$ put
\[
 d(Y)=\sup\{\alpha:\text{there is an $\OD_Y$ surjection }
                                      R\twoheadrightarrow\alpha\}.
\]
By Koellner and Woodin \cite[Theorems~5.1 and~5.6]{KW}, $d(Y)$ is
Woodin in $H$. In their two-parameter notation the first parameter
is always $\varnothing$; only the second varies. Their hypothesis
is $\ZF+\DC+\AD$, which holds in $N$.

\begingroup
\spaceskip=\fontdimen2\font plus \fontdimen3\font minus 1.15\fontdimen4\font
To bound $d(Y)$ and $\chi$ we adapt the reduction argument in
the proof of \cite[Lemma~2.12(1)]{IT}. We first show that
$d(Y)<\Theta^N$ for an arbitrary set $Y$. For each $x\in R$ some real lies outside $\OD_{Y,x}$.
Otherwise, for some fixed $x$, the least definition codes with
parameters $Y,x$ would well-order $R$. To see why $\AD$ precludes such a well-order, suppose one
exists. Enumerate the strategies of both players in a sequence
indexed by the initial ordinal of the continuum. For each
strategy choose the least unused compatible play in the assumed
well-order. There are continuum many compatible plays, and fewer
than that many have been used. Let the first player's payoff
consist precisely of the plays assigned to second-player
strategies. Each strategy then loses its assigned play.\par
\endgroup

In the real game where the first player gives $x$ and the second
must give a real outside $\OD_{Y,x}$, the first player cannot win.
By $\ADR$ the second player has a winning strategy. Its first
response defines a function $f$ with $f(x)\notin\OD_{Y,x}$ for
every $x\in R$. Let $A\subseteq R$ code the graph of $f$ by
interleaving pairs of reals. If $A$ were $\OD_{Y,z}$ for some
real $z$, then $f(z)$ would be $\OD_{Y,z}$ as well.

Every $\OD_Y$ set $B$ of reals is a continuous preimage of $A$.
Indeed, let the players produce
$x,y$ by alternating integers, the second winning when
$x\in B\leftrightarrow y\in A$. A first-player winning strategy
would express $A$ as a continuous preimage of the complement of
$B$, making $A$ definable from $Y$, ordinals and the strategy real.
The second player's winning strategy gives the desired reduction.

For each $0<\alpha<d(Y)$, truncate an $\OD_Y$ surjection onto
a larger ordinal to obtain an $\OD_Y$ prewellordering of $R$ of
length $\alpha$. Code its graph by a set of reals. By the reduction
just proved, this set is the preimage of $A$ under a continuous
map. Thus a real coding the map determines the length of the
prewellordering. Return zero for invalid codes and for lengths
outside $d(Y)$, and reserve a separate code for zero. This gives
a surjection from $R$ onto $d(Y)$.
Since a surjection from $R$ onto an ordinal yields one onto
its successor, $d(Y)<\Theta^N$. For $\chi$, use the set $A$ obtained with
$Y=\varnothing$. For $n>0$ identify $R^n$ with $R$ by interleaving.
A real coding $n$ and a continuous reduction then recovers the
preimage of $A$ as a subset of $R^n$. Return the index of that
set in \eqref{eq:e} at arity $n$ if listed. Give the sole entry
of arity zero a separate code and use its index as the default.
Every entry is reached, so $\chi<\Theta^N$.

For each $\eta<\Theta^N$ let $Y$ be a surjection from $R$
onto $\eta+1$. Then $d(Y)>\eta$. Thus the Woodin cardinals of $H$ are
unbounded in $\Theta^N$. Each is inaccessible
\cite[Exercise~26.10]{Kan}, so $\Theta^N$ is a strong limit in $H$.
By the regularity hypothesis it is inaccessible there, so
$\Lambda\le\Theta^N$ exists.
\end{proof}

We retain the enumeration $e$ and its length $\chi$. From
Lemma~\ref{lem:bound} we need only the existence of the least
inaccessible limit $\Lambda$ of Woodin cardinals above $\chi$
in $H$. Thus one could start with $\ZF+\DC+\AD$ in $N$ and
assume directly that $H$ has such a limit~above~$\chi$.

\subsection{Reading a high set from finite prefixes}
The class $M$ is a transitive inner model of $\ZF$. In $N$, relativize each formula to the class $M$ defined above. Subsets obtained by separation,
replacement images and relative power sets are definable from the
parameters, hence from ordinals and one real by joining finitely
many reals. Their members already have the hereditary property.
Pairing and union work in the same way. All reals and $R$ belong
to $M$, so winning strategies for its integer games belong to $M$.

\Needspace{6\baselineskip}
For each nonempty $a\in M$ there is in $M$ a surjection
\begin{equation}\label{eq:cover}
                         R\times\alpha\twoheadrightarrow a
\end{equation}
for some ordinal $\alpha$. In $N$, for each $x\in a$ take the
least code defining $x$ with \emph{some} real. By replacement
these codes lie in a set initial segment of order type $\alpha$.
Fix $x_0\in a$. At $(z,\xi)$ evaluate code $\xi$ of that segment
with real $z$, returning $x_0$ unless the result is defined and
belongs to $a$. This map is definable from $a,x_0$ and ordinals,
and all its entries have the hereditary property. Hence it lies
in $M$. For a serial relation on $a$, at each step
use the least ordinal index in \eqref{eq:cover} admitting a real
which yields a successor. In $N$ use $\DC$ to choose the successive
reals. Their sequence is coded by one real, and the ordinal
indices and the chain can be reconstructed recursively in $M$.
This proves $M\models\TD$.

Using the finite-support direct limit of the Vop\v enka algebras,
Woodin obtains a generic extension of $H$ in which $R$ is
countable \cite[Lemma~2.12(3)]{IT}. We use the indices
in \eqref{eq:e} to place the whole of $M$ in a small extension
of $H$. An enumeration of $R$ supplies the real parameters.
To recover a set of arbitrary rank, we also need to determine
when two definitions give the same object and when one value
belongs to the other.

\begin{lemma}\label{lem:small}
There are a poset $J\in H$ of $H$-size at most $|\chi|^H$ and
an $H$-generic $g\subseteq J$ such that $M\subseteq H[g]$.
\end{lemma}

\begin{proof}
In a set-generic extension of $N$ obtain $c:\omega\to R$ by forcing with
finite sequences from $R$ ordered by end extension. Every real of
$N$ occurs by density. The poset $J$ uses the indices in
\eqref{eq:e}. We describe the order by referring to the
corresponding entries. Put $(m,C)\le(n,B)$ if $m\ge n$ and
every member of $C$ restricts to a member of $B$.
The order on indices is hereditarily ordinal definable. Let
\[
       g=\{k:e(k)=(n,B)\text{ and }c\upharpoonright n\in B\}.
\]
Intersecting the corresponding cylinders proves directedness.
If $D\in H$ is dense, fix $n$ and consider the tuples of length
$n$ with no extension belonging to an entry of $D$ of length
at least $n$. These tuples form an ordinal definable set. If it
were nonempty it would itself give a condition with no extension
in $D$. Thus the finite sequences meeting $D$ are dense for the
forcing giving $c$, and $g$ meets $D$.

The indices of the cylinders testing the digits at each position
form a table in $H$, so $c\in H[g]$. To recover an arbitrary
$x\in M$, bound the definition codes for the points of
$\operatorname{tc}(\{x\})$ as above, using $\varnothing$ for
undefined values. For each pair of codes the two relations on
their real arguments testing equality and membership of the
values are ordinal definable in $N$. Pull these tests back to any
finite prefix long enough to contain the two argument positions.
Their indices, with a separate symbol for the empty relation,
again form a table in $H$: the table is ordinal definable and
uses only ordinal data.

In $H[g]$ use pairs $(\xi,i)$, where $\xi$ is a code index
below the chosen bound and $i$ is a position in $c$. In $H[g]$ we can determine whether two such pairs have equal
values and whether the first value belongs to the second.
A nonempty test holds at the actual prefix exactly when its index
belongs to $g$. An empty test always fails. Thus we recover both
relations before identifying the values themselves.

Externally choose a pair naming $x$. The pair itself belongs to
$H[g]$, since its coordinates are ordinals. In $H[g]$, start at
this pair, take all names reachable by finitely many downward
membership steps, and quotient by the equality test. Externally,
evaluation identifies the quotient with
$\operatorname{tc}(\{x\})$ under membership. Indeed, every member
of this transitive closure has a code below the bound, and every
required real occurs in $c$. The quotient is therefore well-founded
and extensional in $H[g]$. Its transitive collapse sends the class
of the starting pair to $x$.
\end{proof}

\Needspace{5\baselineskip}
\subsection{Protecting the intermediate model}
Put $\lambda_0=(|\chi|^+)^H$. For a poset $P\in H$ take $F$
generic over $H[g]$, hence also over $M$. The absence of new reals over $H[g]$ alone would not rule out
the possibility that a set of reals in $H[g]\setminus M$
enters $M[F]$. Ikegami and Trang
\cite[Theorem~5.1, Case~2 of the proof]{IT} also use a small
Vop\v enka forcing over $\HOD$ in proving preservation of
$\AD$ for a specific forcing at $\Theta$. Here we need a
statement about the intermediate model for every forcing in
$H$ of the indicated closure.

\begin{lemma}\label{lem:protect}
Suppose $P$ is $<\lambda_0$-closed in $H$. Then $Z=M[F]$
satisfies $\TD$, has the same reals and sets of reals as $M$,
and has no new countable sequences of members of any $a\in M$.
\end{lemma}

\begin{proof}
First work in $N$. For any ordinal definable family
$(D_z:z\in R)$ of dense open subsets of $P$, the intersection
is dense. Below a prescribed condition, run a recursion in $H$
through the nonempty unary entries $B$ of \eqref{eq:e}. At the
step for $B$ strengthen the condition into $D_z$ for some
$z\in B$. The relation on indices and conditions saying that
such a $z$ exists belongs to $H$: it is ordinal definable and
all its arguments are hereditarily ordinal definable. Choose
conditions in $H$. No choice of a real from each $B$ is needed.
Closure gives lower bounds at limits and at the end. If the final
condition $q$ missed a requirement, the set
$\{z\in R:q\notin D_z\}$ would be nonempty and ordinal definable
in $N$, since $q\in H$. At the step for this very set we entered
$D_z$ for one of its members $z$. Openness gives $q\in D_z$, a
contradiction.

Now fix $p\in F$ and a name in $M$ that $p$ forces to be a
subset of $R$.
We want to decide membership in this set for every real at once.
The name itself may require a real parameter. Fix its ordinal
definition code and vary the real parameter $z$ as well as the
real $x$ whose membership we test. This gives an ordinal definable
family in $N$, since $P$ and $p$ belong to $H$.

For the pair $(z,x)$ impose no restriction if the code with
parameter $z$ fails to give a name in $M$ forced by $p$ to be a
subset of $R$. Otherwise accept a condition incompatible with $p$
or a condition below $p$ deciding membership of $x$ in that name.
Each requirement defines a dense open set. We compute the
forcing relation of $M$ inside $N$ by relativization. Code the pairs $(z,x)$ by reals.
By the preceding argument the
conditions deciding every bit of the original name are dense
below $p$. This last dense set is definable in $M$ from the
original name and $p$. Hence $F$ meets it and one condition in
$F$ defines the entire value in $M$. For a name forced by $p$
to be an $\omega$-sequence of ordinals, use the same construction
with an integer position in place of the test real. Below $p$
it is dense to decide the ordinal at that position, since forcing
adds no ordinals. A single condition decides all entries, so replacement in $M$
recovers the sequence. In particular all reals are
old, so the subset argument covers every set of reals in $Z$.

It remains to obtain $\DC$ before choosing any sequence of names.
Every nonempty set in $Z$ still admits a surjection as in
\eqref{eq:cover}: cover the set of subname-condition pairs in
a name and evaluate those whose conditions belong to $F$, using
one actual member as default. Given a serial relation, start
at one point and use the least feasible ordinal index at each
step as before. In $Z$ form the tree of legal finite histories
of real arguments. Each history determines the ordinal choices
made so far. The tree is coded by a subset of $R$, hence belongs
to $M$. It has no terminal node in $M$ since the real domain
has not changed. Use $\DC$ in $M$ to get a branch and replay
it in $Z$. This proves $\DC$ there, and preservation of sets
of reals gives $\AD$.

Finally, let $a\in M$ be nonempty and consider a sequence in
$Z$ of elements of $a$. In $Z$ use $\DC$ to choose preimages
under a surjection in $M$ of the form
\eqref{eq:cover}. Both the real sequence and the ordinal sequence
are old, so the sequence itself is old.
\end{proof}

\section{Families with delayed solutions}\label{sec:delay}

Consider one row of a family of pairs. Its two members will be
sets of columns added at a low cardinal $\lambda$. A second
forcing adds a binary sequence of length $\beta>\lambda$. At
each position use the bit to select a member of the pair.
Exchanging the two members and complementing every bit leaves
the selected member unchanged at every position. If we leave a bounded set of bits unchanged, the two functions
still agree eventually. These exceptions allow us to exchange
the members of the pair while fixing a prescribed forcing
condition. To exclude a shorter solution, we will show how to
read a tail of its binary labels without the high bits.

\subsection{Intervals and products}

All the following forcing notions, groups and supports are formed
in $H$. Let $(\delta_\xi:\xi<\Lambda)$ enumerate the Woodin
cardinals in $(\chi,\Lambda)$ in increasing order. Put
\[
 \nu_\xi=\sup(\{\chi\}\cup\{\delta_\zeta:\zeta<\xi\}),\qquad
 \lambda_\xi=|\nu_\xi|^+,\qquad \beta_\xi=\delta_\xi^+ .
\]
Every inaccessible $\rho\in(\chi,\Lambda)$ lies in an interval
\begin{equation}\label{eq:interval}
                       \lambda_\xi<\rho\le\delta_\xi .
\end{equation}
Indeed, take the first $\delta_\xi\ge\rho$. If $\nu_\xi=\rho$,
then $\rho$ is an earlier inaccessible limit of Woodin cardinals,
contrary to the choice of $\Lambda$. This also proves
$\nu_\xi<\delta_\xi$ at limit indices. In all subsequent
extensions the symbols $\lambda_\xi,\beta_\xi$ denote these
fixed ordinals, not successors recomputed in the extension.

Write $\Fn(A,B,{<}\tau)$ for partial functions from $A$ to $B$
of size less than $\tau$, ordered by extension. Define
\[
\begin{aligned}
 I_\xi&=\lambda_\xi,&
 C_\xi&=I_\xi\times 2\times\lambda_\xi,\\
 P_\xi&=\Fn(C_\xi\times\lambda_\xi,2,{<}\lambda_\xi),&
 Q_\xi&=\Fn(I_\xi\times\beta_\xi,2,{<}\beta_\xi).
\end{aligned}
\]
Form the full support product $P=\prod_{\xi<\Lambda}
(P_\xi\times Q_\xi)$. It is $<\lambda_0$-closed in $H$. Take $F$
generic over $H[g]$ and write
\[
                  D=H[g,F],\qquad Z=M[F].
\]
Lemma~\ref{lem:protect} applies to $Z$. In $D$ the axiom of choice
holds, and $(g,F)$ is generic over $H$ for~\mbox{$J\times P$}.

We split the product just after $P_\xi$. This leaves the columns
at $\xi$ available on the left, while the right side starts with
$Q_\xi$. Proposition~\ref{prop:delay} will use this cut to read
a short binary sequence. For preservation we choose the cut
according to the inaccessible cardinal under consideration.

\begin{lemma}\label{lem:split}
At an interval \eqref{eq:interval} factor $J\times P=L_\xi\times T_\xi$,
where
\begin{equation}\label{eq:split}
\begin{aligned}
 L_\xi&=J\times\prod_{\zeta<\xi}(P_\zeta\times Q_\zeta)\times P_\xi,\\
 T_\xi&=Q_\xi\times\prod_{\zeta>\xi}(P_\zeta\times Q_\zeta).
\end{aligned}
\end{equation}
Over the $L_\xi$-extension, $T_\xi$ adds no sequence of ordinals
of length less than $\beta_\xi$. In $D$ the inaccessible cardinals
and the Woodin cardinals in $(\chi,\Lambda)$ are the same as in
$H$, and $\Lambda$ is still inaccessible.
\end{lemma}

\begin{proof}
In $H$, $|\xi|\le|\nu_\xi|$, and all earlier $\beta_\zeta$
are at most $\lambda_\xi$. Each earlier factor and the current
$P_\xi$ have size at most $2^{\lambda_\xi}$, by coding partial
functions as subsets. Including $J$ we get
$|L_\xi|\le (2^{\lambda_\xi})^{\lambda_\xi}<\rho$.
In $H$ the tail is $<\beta_\xi$-closed, since
$\lambda_\zeta\ge\beta_\xi$ for $\zeta>\xi$. As
$|L_\xi|<\rho<\beta_\xi$, Lemma~\ref{lem:tail} below shows that
over the $L_\xi$-extension the tail adds no sequence of ordinals
of length less than $\beta_\xi$. The cut in \eqref{eq:split}
therefore leaves all the columns at $\xi$ available when we
read such a sequence.

Since $|L_\xi|<\rho$, forcing with $L_\xi$ preserves the
inaccessibility of $\rho$. By the corollary of Hamkins and
Woodin \cite{HW}, $\rho$ is Woodin in the $L_\xi$-extension
if and only if it is Woodin in $H$. Since
$\rho<\beta_\xi$, the tail adds neither a short cofinal map
into $\rho$ nor subsets of smaller ordinals. Thus $\rho$ remains
inaccessible. The two extensions agree through $V_{\rho+1}$ by
Lemma~\ref{lem:tail}, so Lemma~\ref{lem:local} applies to the tail.
No new inaccessible cardinal can appear. A short cofinal map,
a bijection with a smaller ordinal or an injection into a lower
power set in the ground model still witnesses the same failure
in the extension. The surviving Woodin cardinals are
unbounded in $\Lambda$, so $\Lambda$ is a strong limit. Any
proposed cofinal sequence in $\Lambda$ of length less than
$\Lambda$ already occurs in an $L_\xi$-extension: choose
$\delta_\xi$ above the length and use the cut for $\rho=\delta_\xi$.
This is impossible since $|L_\xi|<\Lambda$ in $H$.
\end{proof}

\subsection{The symmetry}
Fix a coordinate $\xi$ and abbreviate $\lambda_\xi,\beta_\xi,
I_\xi,C_\xi$ by $\lambda,\beta,I,C$, respectively. The low generic gives a subset
$a_{i,j,k}$ of $\lambda$ for each column $(i,j,k)\in C$. Distinct columns yield distinct subsets of $\lambda$, since
we can assign opposite bits to any two columns at a fresh
position. Let $f_i:\beta\to 2$ be row $i$ of the
high generic. Set
\[
 A_{i,j}=\{a_{i,j,k}:k<\lambda\},\qquad
 A_i=\{A_{i,0},A_{i,1}\},\qquad
 \vec A_\xi=(A_i:i\in I).
\]
For bounded $d\subseteq\beta$ in $H$ put
\begin{equation}\label{eq:solution}
 \begin{aligned}
 h_{i,d}(t)&=A_{i,\,f_i(t)\oplus\mathbf 1_d(t)}\quad(t<\beta),\\
 B_i&=\{h_{i,d}:d\in\Pow(\beta)^H,\ \sup d<\beta\},\qquad
 \mathcal B_\xi=(B_i:i\in I),
 \end{aligned}
\end{equation}
where $\oplus$ denotes addition modulo two. Any two functions
in $B_i$ agree beyond a bound, so $\mathcal B_\xi$ is a solution
of length $\beta$. We retain the set $B_i$ without requiring a
simultaneous choice of one function from each row.

A permutation $\pi$ of the low columns preserves rows and may
exchange the two sides of a row, with arbitrary bijections on
the column indices within the sides. Let $\epsilon_i(\pi)$ be
the exchange bit. At high positions $(i,t)$ keep the domain fixed
but add to the written bit
\begin{equation}\label{eq:flip}
                  \epsilon_i(\pi)\oplus\mathbf 1_b(i,t),
       \qquad b\subseteq I\times\beta,\quad |b|^H<\beta .
\end{equation}
Take the full product $\Gamma$ of these groups in $H$. A support
$K$ is a sequence in $H$ with $K_\xi\subseteq C_\xi$ and
$|K_\xi|^H<\lambda_\xi$. Its fixing group fixes every listed
column and requires $b$ to be empty on every row touched by the
support, at each coordinate. It need not be trivial at other
rows. Conjugation carries a fixing group to the fixing group
of the permuted support: the extra flips commute and cancel in
conjugation. Finite unions of supports are supports. There is no
finiteness restriction on the number of active coordinates.

For the general method of symmetric extensions, compare
\cite{Kar}. We use the groups and supports defined above as
parameters in $M$.
A name is symmetric if a fixing group fixes it literally, and
hereditarily symmetric if it and all its iterated subnames are
symmetric. Write $\HS$ for these names in $M$, and put
\[
                      Y=\{\tau_F:\tau\in\HS\},\qquad X=V_\Lambda^Y.
\]
We use one symmetric extension of $M$ for the entire product.
Appendix~\ref{app:sym} verifies the axioms in $Y$ over the ground
without choice. It also produces a set of names in $M$ whose
values in $D$ form $X$. We need this last fact to code $X$ in
Section~\ref{sec:coding}.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:sym}
We have $M\subseteq Y\subseteq Z$ and $Y\models\TD$.
Moreover $X\in D$ is a transitive model of $\TD$ of height
$\Lambda$, and for every $\xi<\Lambda$ both $\vec A_\xi$
and $\mathcal B_\xi$ belong to $X$.
\end{lemma}

\begin{proof}
The model assertions for $Y$ and the existence in $D$ of the
set $V_\Lambda^Y$ are proved in Appendix~\ref{app:sym}.
To apply the rank argument of Lemma~\ref{lem:rank}, note that
$X$ is a set in both $Y$ and $D$, and $Y\subseteq Z\subseteq D$.
For any replacement instance over $X$, satisfaction for this
same set structure gives the same image in $Y$ and in $D$.
In $D$ its ranks are bounded below $\Lambda$ by
Lemma~\ref{lem:split}. Hence the image formed in $Y$ belongs
to $X$. This uses no definition of $Y$ in $D$. The remaining
rank arguments, including those for $\DC$ and integer games,
are as in Lemma~\ref{lem:rank}.

For the two families use canonical names. A column name is supported
by its column, and one column in a row supports each of the two
sides there. The unordered pair and the indexed family of pairs
are invariant. Write a function name in \eqref{eq:solution} using
all conditions deciding the relevant bit and the corresponding
side name. Under an exchange the change of side cancels the
first summand of \eqref{eq:flip}. The remaining change replaces
$d$ by $d\mathbin{\triangle} b_i$, where
$b_i=\{t<\beta:(i,t)\in b\}$. Since $|b|^H<\beta$ and $\beta$ is regular in $H$, the
section $b_i$ is bounded in $\beta$. Thus $d\mathbin{\triangle}b_i$
is bounded as well. Fixing one column in row $i$ prevents
an exchange there and requires $b_i=\varnothing$, so that
column supports each function in the row. The full group permutes the names of the functions in each
$B_i$. It therefore fixes the name of each $B_i$ and that of
the indexed family. Standard pair names
commute with the action, so these are hereditary supports.
At coordinate $\xi$ the columns are subsets of $\lambda_\xi$
and the functions have domain $\beta_\xi$. Forming the pairs,
graphs and indexed families adds only finitely many rank levels
above $\beta_\xi$, so both families have rank below
$\beta_\xi+\omega<\Lambda$.
\end{proof}

\subsection{No earlier solution}
Suppose a solution has length less than $\beta_\xi$. Fix a name for such a solution and a condition forcing it
to be one. Choose a row that meets neither the support of the
name nor the low columns used by the condition.
Label the two sides of this row by $0$ and $1$. A function in the row
then determines a binary sequence of the same length. By
Lemma~\ref{lem:split} we can read the sequence from the low part
of the product. We reduce the support of its name twice. First we
use the columns supporting the function, together with those
needed for the solution and the forcing condition. Then we
compare the function with a translate in the same row. Eventual
agreement lets us name the common tail of their binary sequences
using only the shared columns. Exchanging the sides will fix that
tail of labels but reverse the choices they represent.

\begin{proposition}\label{prop:delay}
For each $\xi<\Lambda$,
\[
 X\models\min\{\theta:\exists B\ E(\vec A_\xi,\theta,B)\}
                                                    =\beta_\xi .
\]
\end{proposition}

\begin{proof}
The upper bound is \eqref{eq:solution}. Suppose that $B\in X$
is any solution of length $\theta<\beta=\beta_\xi$. Choose an
$\HS$ name $\dot B$ for $B$. By bounded absoluteness,
$D\models E(\vec A_\xi,\theta,B)$. Work with ordinary forcing
over $H[g]$ after adjoining the actual generics at all coordinates
below $\xi$. The remaining product is $P_\xi\times T_\xi$.
Partial evaluation of names commutes with
the automorphisms at $\xi$, so the original support still gives
literal invariance there. All individual low conditions, high
conditions and local supports used below are elements~of~$H$.

\smallskip\noindent\emph{Reading one member at the low coordinate.}
Choose $(p,q)$ in the actual generic so that $(p,q)$ forces
$\dot B$ to be a solution of length $\theta$. Enlarge the local support of
$\dot B$ by the columns used by $p$ and call the result $S$.
Since $|S|^H<\lambda$, some row $i$ is untouched by $S$. In the
actual extension choose one $h\in B(i)$. As $Y$ is transitive,
$h\in Y$, so we may choose an $\HS$ name $\dot h$ for it.
The sequence $u:\theta\to 2$ given by
$h(t)=A_{i,u(t)}$ is in the $L_\xi$-extension by
Lemma~\ref{lem:split}, since $\theta<\beta$. Over the model
with the earlier generics already adjoined, this is just the
extension by $P_\xi$. Take a $P_\xi$-name $\sigma$ for $u$.
By the truth lemma some $(p_1,q_1)\le(p,q)$ in the actual
generic forces that $\sigma$ is a binary string of length
$\theta$ and that
\[
      \dot h\in\dot B(i),\qquad
      \dot h(t)=\dot A_{i,\sigma(t)}\quad(t<\theta).
\]
In $H$ take the union $K$ of $S$, the local support of $\dot h$,
one column in row $i$ and all columns used by $p_1$. This uses
only finitely many old sets, although the choice of which sets
to use was made in the extension.

Below $p_1$ we can replace $\sigma$ by a name on the columns in
$K$. Indeed, any permutation within sides that fixes $K$ pointwise
and acts trivially on the high coordinates fixes $\dot h$, both
side names and $(p_1,q_1)$. Thus $(p_1,q_1)$ forces $\sigma$ to
equal its translate. Since both names use only the low factor,
$p_1$ alone forces this equality. If two
low extensions of $p_1$ with compatible restrictions to $K$
decided a bit differently, we could move the outside columns of
one away from those of the other. The translated condition would then be compatible with the
other one, although they force opposite values for the same bit. The permutation exists in $H$:
each side has $\lambda$ columns and fewer than $\lambda$ are used.
Project to $K$ all extensions of $p_1$ deciding a given bit,
keeping their decisions. The two kinds of decisions together
are dense below $p_1\upharpoonright K$: any condition there
extends $p_1$ when viewed as a low condition, and we can decide
the bit before projecting back. Opposite decisions are incompatible
by the preceding argument. Use just the positive projections,
paired with the check name for the position, to name the set of
ones. Below $p_1$ its characteristic function agrees with the
original string. Continue to write $\sigma$ for it.

\smallskip\noindent\emph{Reducing the tail to the intersection.}
Choose a permutation $\pi$ within sides fixing $S$ and moving
$K\setminus S$ off $K$, with trivial high action. Now $p_1$ and
$\pi p_1$ agree on their common columns, and $\pi$ fixes $\dot B$.
Below $(p_1\cup\pi p_1,q_1)$ the two strings describe members
of the same row, since $\pi$ preserves the side names and fixes
$q_1$. Strengthen this condition to $(p_2,q_2)$ and decide
$t_0<\theta$ so that
\[
           \sigma(t)=(\pi\sigma)(t)\qquad(t_0\le t<\theta)
\]
is forced. This equality involves only low names. It is forced by
$p_2$ restricted to $K\cup\pi K$: a contrary extension on those
columns could be combined with the omitted part and $q_2$.

Since $K\cap\pi K=S$, we can now project from $K$ to $S$.
Fix $t\in[t_0,\theta)$. Suppose two extensions of
$p_2\upharpoonright K$ on $K$ decide opposite values of
$\sigma(t)$ but have compatible restrictions to $S$. Merge
these restrictions, adjoin the part of $p_2$ on $\pi K\setminus S$,
and extend on $\pi K$ to decide $(\pi\sigma)(t)$. The resulting
condition meets $K$ only on $S$, where it extends both
restrictions. We can therefore join it to either original
extension separately. Both joins extend
$p_2\upharpoonright(K\cup\pi K)$, so one contradicts the forced
equality. For each such $t$, project the deciding extensions of
$p_2\upharpoonright K$ to $S$. The projections are dense below $p_2\upharpoonright S$.
Given a condition there, first restore the part of $p_2$ on
$K\setminus S$, then decide the bit on $K$ and project back to $S$. As before
the positive projections give an $S$-name $\tau$ for the tail
below $p_2$. The name for its set of ones uses only check names
for ordinals and conditions restricted
to $S$. Hence any column permutation fixing $S$ fixes this
name literally, even when accompanied by high flips. All
restrictions and finite unions of compatible conditions here
are in the original poset.

\smallskip\noindent\emph{Exchanging the two sides.}
Exchange the sides in row $i$, sending the columns used there by
$p_2$ to fresh columns on the opposite sides. Leave all other
rows unchanged. For the correction $b$ in \eqref{eq:flip} use
exactly the positions in row $i$ written by the $Q_\xi$-part of
$q_2$. This set is in $H$ and has size less than $\beta$ there.
The resulting automorphism fixes $q_2$, $\dot B$ and $\tau$,
and the translated low condition is compatible with $p_2$.

Write $\sigma^*$ and $\dot h^*$ for the images of $\sigma$
and $\dot h$ under the exchange. Below $(p_2,q_2)$,
$\sigma$ agrees with $\tau$ on the tail. Below its translate,
$\sigma^*$ agrees there with the same $\tau$, since the exchange
fixes $\tau$. At a common extension the labels therefore agree,
but the exchange has reversed the two side names. Hence at every
$t\in[t_0,\theta)$ the two members $\dot h,\dot h^*$ of $\dot B(i)$
take the distinct values $\dot A_{i,\tau(t)}$ and
$\dot A_{i,1-\tau(t)}$, respectively.
Taking the maximum of $t_0$ and any proposed bound for agreement
contradicts eventual equality. The correction to the high bits allows the exchange to fix
$q_2$ without affecting the tail name, which uses only columns
in $S$.
\end{proof}

\subsection{Covering all bases}

\begin{corollary}\label{cor:miss}
The set $X$ satisfies $\neg\Psi_E$. At every base $\rho$ in $X$,
\[
                         V_\rho^X\not\prec_{\Sigma_1}X .
\]
\end{corollary}

\begin{proof}
Such a $\rho$ exceeds $\omega+\omega$. By \eqref{eq:e},
$e\in M\subseteq Y$ and its values lie in $V_{\omega+\omega}^M$.
The graph has rank below $\max(\chi,\omega+\omega)+\omega<\Lambda$,
so $e\in X$. If $\rho\le\chi$, the inverse of
$e\upharpoonright\rho$ would therefore map a subset of
$V_{\omega+\omega}^X$ onto $\rho$. Thus
$\chi<\rho<\Lambda$. In $H$ the ordinal $\rho$ is inaccessible:
otherwise a short cofinal map, a bijection with a smaller ordinal
or an injection of $\rho$ into a lower power set would belong to
$V_\Lambda^H\subseteq X$. In the last case invert the injection
on its range.

Take $\xi$ as in \eqref{eq:interval}. The rank of
$\vec A_\xi$ exceeds $\lambda_\xi$ by only finitely many steps,
so $\vec A_\xi\in V_\rho^X$. By Proposition~\ref{prop:delay}, however, the least length of
a solution in $X$ is $\beta_\xi>\rho$. A solution
in $V_\rho^X$ would, by bounded absoluteness of $E$, be a
solution in $X$ of length below $\rho$. In particular, the
$\Sigma_1$ assertion $\exists\theta\,\exists B\,
E(\vec A_\xi,\theta,B)$ holds in $X$ and fails in $V_\rho^X$.
The same family disqualifies $\rho$ in \eqref{eq:psi}. As $\rho$
varies, we change the family inside the single~model~$X$.
\end{proof}

\section{Coding the countermodel}\label{sec:coding}

The set $X$ of Lemma~\ref{lem:sym} belongs to $D$. Since its
height is $\Lambda$, it cannot serve as a parameter in
$V_\Lambda^D$. Instead we code the sets $X\cap V_\delta$ into
the continuum function, using each Woodin cardinal $\delta$ above
$\chi$ and below $\Lambda$ as the start of a block. We can then recover $X$ without naming the cutoff $\chi$.

\subsection{The code at one position}
Work in $D$. By Lemma~\ref{lem:split}, $\Lambda$ is still the first
inaccessible limit of Woodin cardinals above $\chi$. For each
Woodin cardinal $\delta\in(\chi,\Lambda)$, the set
$X\cap V_\delta$ contains all ordinals below $\delta$ and
$|V_\delta|=\delta$. Choose a bijection from $\delta$ onto
$X\cap V_\delta$. Pull membership back along this bijection and
code the resulting relation by $a_\delta\subseteq\delta$,
ordering pairs first by their maximum and then lexicographically. This order has type $\delta$, since each proper
initial segment has size less than $\delta$.

Starting at $s^\delta_0=\delta$, take the next strictly larger
strong limit cardinal at each successor step and suprema at limits.
Write one bit at each
\[
        s=s^\delta_{\alpha+1},\qquad \alpha<\delta,\qquad
        \varepsilon=\mathbf 1_{a_\delta}(\alpha).
\]
These positions and their next strong limits are below every
inaccessible above $\delta$, since strong limits are unbounded
below an inaccessible and the recursion is shorter than it.
The blocks for distinct $\delta$ are disjoint.

\Needspace{8\baselineskip}
\begin{lemma}\label{lem:bit}
Fix a writing position $s$ in $D$. Let $k=s^+$ and let $r$ be
the next strong limit above $s$ in $D$. There is a $<k$-closed
forcing $U_s$ of size less than $r$ that preserves $s$ and $k$
and forces the following equivalence, with $s^{++}$ computed
in the extension:
\begin{equation}\label{eq:bit}
                     2^{s^+}>s^{++}
                     \quad\Longleftrightarrow\quad\varepsilon=1 .
\end{equation}
\end{lemma}

\begin{proof}
First force with $\Fn(k,\Pow(s),{<}k)$. Closure preserves $s,k$
and all subsets of $s$, and the generic map covers the old power
set. Now $2^s=k$, so $k^{<k}=(2^s)^s=k$. For the second step
we use $k^+$ as computed in this first extension. It can differ
from $(k^+)^D$.

If $\varepsilon=0$, in this extension force with
$\Fn(k^+,\Pow(k),{<}k^+)$. By the same argument $2^k=k^+$.
If $\varepsilon=1$, put $\mu=(2^k)^+$ in the first extension
and use $\Fn(\mu\times k,2,{<}k)$. This forcing is $<k$-closed
and has the $k^+$-chain condition. Indeed, take an elementary
substructure of a sufficiently large $H_\vartheta$, of size $k$,
containing the poset, $k$ and a proposed maximal antichain,
containing $k$ pointwise and closed under sequences of length
less than $k$.
Such a structure is obtained by a chain of length $k$ using
$k^{<k}=k$. If a member of the antichain lies outside the
structure, its restriction to coordinates in the structure is
in the structure. By elementarity some antichain member inside
is compatible with this restriction. Its domain has in the
structure an enumeration of length less than $k$. Since all
indices are in the structure, so are all its coordinates.
It is therefore compatible with the original member, a contradiction.
Thus the second forcing preserves both $k^+$ and $\mu$.
For any two distinct indices below $\mu$ we can force their
columns to differ by assigning opposite bits at a fresh position.
The generic therefore gives $\mu>k^+$ distinct subsets of $k$.

We estimate the size of the two-step forcing in $D$. Put $w=2^s$ and $b=2^{w\cdot k}$.
The first forcing has size at most $w^s=w$, since each domain
has size at most $s$ and $k\le w$. Subsets of $k$ in the first
extension have names coded by subsets of the product of the
first forcing with $k$. There are at most $b$ such codes in $D$.
Both $b$ and $b^+$ remain cardinals since $w<b$. Consequently
the new $k^+$ and $(2^k)^+$ are at most $(b^+)^D$.
Code each second condition by a subset of a
fixed finite power of this bound, including its function values.
Names for such codes can be taken to be relations between code
positions and first conditions. Hence the two-step forcing can
be presented with size at most $2^{w\cdot b^+}<r$.
Given a descending sequence of length less than $k$, first
take a lower bound for the first coordinates. Below that
condition choose a name for a lower bound for the second
coordinates and recode the name by a relation of the same
kind. Thus the small presentation itself is $<k$-closed.
\end{proof}

\subsection{Preserving the reading positions}
Let $K$ be generic over $D$ for the full support product of the
$U_s$ over all writing positions, and put $W=V_\Lambda^{D[K]}$.

We cut the product just after a writing position to protect
the bit written there. We also cut at each inaccessible
$\rho\in(\chi,\Lambda)$ to check that it is Woodin after
forcing precisely when it was Woodin in $D$.

\begin{lemma}\label{lem:read}
In $D[K]$ the cardinal $\Lambda$ is inaccessible and the Woodin
cardinals in $(\chi,\Lambda)$ are unchanged. Given any such
$\delta$, the recursion in $W$ finds the original strong limit
positions, and \eqref{eq:bit} recovers $a_\delta$.
\end{lemma}

\begin{proof}
Fix a writing position $s=s^\delta_{\alpha+1}$. Let
$t=s^\delta_\alpha$ be its predecessor in the recursion and $r$
the next strong limit above $s$ in $D$. The product of the
earlier factors has size less than $s$. There are at most $t$ earlier factors.
Apart from $U_t$, if it occurs, each has size at most $t$, so
their product with $U_t$ omitted has size at most $2^t<s$.
If $U_t$ occurs, it has size less than $s$ by
Lemma~\ref{lem:bit}.
The product through $s$ has size less than $r$. The remaining
product is $<r^+$-closed in $D$, so over the product through $s$
it adds no ordinal sequence of length at most $r$, by
Lemma~\ref{lem:tail}.

Factor the product through $s$ with $U_s$ first, keeping all
factors as defined in $D$. Since $U_s$ is $<s^+$-closed, it
preserves $s$ as a strong limit. In the $U_s$-extension the product of the
earlier factors still has size less than $s$. Forcing with
this product preserves all cardinals at least $s$ and the values
of the continuum function there. Indeed, for an infinite cardinal $\tau\ge s$
and a poset of size $v<s$ the number of subset names needed is
at most $2^{\tau\cdot v}=2^\tau$. For $\tau<s$ the corresponding
bound is less than $s$. Thus $s$ is still a strong limit and
\eqref{eq:bit} survives. The product through $s$ has size
less than the ground strong limit $r$, so the same counting
argument preserves $r$ as a strong limit. In particular the new
$s^{++}$ and $2^{s^+}$ are below $r$. The tail cannot add a
subset or comparison map relevant to \eqref{eq:bit}, since it
adds no ordinal sequence of length at most $r$.

For an inaccessible $\rho$ of $D$ in $(\chi,\Lambda)$ the Woodin
cardinals in $(\chi,\rho)$ are bounded below $\rho$, by minimality
of $\Lambda$. Hence fewer than $\rho$ blocks start below $\rho$,
all their positions are below $\rho$, and the product there
has size less than $\rho$. All remaining positions are above
$\rho$ and their product is $<\rho^+$-closed in $D$.
As in Lemma~\ref{lem:split}, apply the corollary of Hamkins
and Woodin \cite{HW} to the small part and
Lemmas~\ref{lem:tail} and~\ref{lem:local} to the rest.
This preserves precisely the old Woodin cardinals in the interval,
since there are no new inaccessibles. Their unboundedness gives
the strong limit property at $\Lambda$, and any short sequence
cofinal in $\Lambda$ would already occur after the small part at
a $\rho$ above its length.

The starting points and all successor positions have now been
preserved. At a limit position the supremum of the preserved
strong limits is again a strong limit. An old noncardinal cannot
become a cardinal, and an old injection of a cardinal into a
lower power set persists. Thus no new strong limit can intervene.
The recursion finds precisely the intended positions.
Finally, below the inaccessible $\Lambda$ all power sets and
comparison maps used at a given position have rank below
$\Lambda$. Thus $W$ computes the same bits. It also contains
the full $V_{\rho+1}$ for each inaccessible $\rho<\Lambda$,
so Lemma~\ref{lem:local} applies to this truncation as well.
\end{proof}

\subsection{Recovering the class}
The bound $\chi$ was used to choose the writing positions.
To avoid using it as a parameter in $W$, we test for membership
at unboundedly many starting points. For each Woodin cardinal
$\delta$ in $W$, read the $\delta$ bits by the recursion above
and undo the pairing. If the resulting
relation is isomorphic to membership on a transitive set, denote
that set by $M_\delta$. In $W$ use the parameter-free definition
\begin{equation}\label{eq:recover}
 x\in X^\dagger\ \longleftrightarrow\
 \forall\eta\in\Ord\ \exists\delta>\eta\
 [\,\delta\text{ is Woodin},\ M_\delta\text{ exists and }x\in M_\delta\,].
\end{equation}
The last clause quantifies over two witnesses in $W$, a
transitive set containing $x$ and an isomorphism from the
decoded relation onto membership on that set. Changing the
readings on a bounded set of starting points does not affect
this definition.

\begin{proof}[Proof of Theorem~\ref{thm:B}]
By Lemma~\ref{lem:read}, $W$ satisfies $\ZFC$ and has arbitrarily
large Woodin cardinals. For every Woodin $\delta>\chi$ in $W$,
the old transitive set $X\cap V_\delta$ and its enumerating
isomorphism have rank below $\Lambda$. Hence both are in $W$ and
uniqueness of the collapse gives
\[
                         M_\delta=X\cap V_\delta .
\]
If $x\in X$, every Woodin $\delta$ above both $\chi$ and
$\rank(x)$ gives $x\in M_\delta$. Conversely, if $x$ satisfies
\eqref{eq:recover}, take $\eta=\chi$ in that formula. The resulting
$\delta$ gives $x\in M_\delta\subseteq X$. Thus $X^\dagger$ is
exactly $X$, now a proper class of $W$. We used $\chi$ to verify
the definition, but the formula itself has no parameter.

For each standard formula, induction on its complexity shows
that relativizing it in $W$ to \eqref{eq:recover} gives the same
truth value as evaluating it in the set structure $(X,\in)$
outside $W$. Lemma~\ref{lem:sym}
and Corollary~\ref{cor:miss} therefore give
$X^\dagger\models\TD+\neg\Psi_E$. Theorem~\ref{thm:A} applies
to every diagram in $W$.

\Needspace{5\baselineskip}
Finally, in $W$ take a measurable $\kappa$ below a Woodin
cardinal \cite[Exercise~26.10]{Kan}. Lemma~\ref{lem:rank} gives a
transitive set $V_\kappa^{X^\dagger}$ of height $\kappa$ satisfying
$\TD$. Lemma~\ref{lem:supply} gives a diagram in $W$ with the
theory of this segment, so $\mathcal G$ is nonempty.
Since $\mathcal G\subseteq\mathcal A$, we have
$C(\mathcal A)\subseteq C(\mathcal G)$. The inclusion is strict:
$\Psi_E$ holds in every interpretation by Theorem~\ref{thm:A}
and fails in $X^\dagger$.
\end{proof}

\section{Can one present the same countermodel?}\label{sec:obstruction}

Continue in $W$ and write $X$ for the class defined by
\eqref{eq:recover}. By Theorem~\ref{thm:B}, no diagram in $W$ agrees with $X$
on all parameter-free $\Sigma_2$ sentences. The stronger requirement here is to recover the class $X$
itself. We consider, in turn, tables with a larger
set of labels, a single existential definition of whole rank
segments, and ordinary diagrams in forcing extensions of $W$.

Put $B_\alpha=X\cap V_\alpha^W$. By Lemma~\ref{lem:rank} and
Corollary~\ref{cor:miss}, for every inaccessible $\kappa$ of $W$,
\begin{equation}\label{eq:fail}
                        B_\kappa\not\prec_{\Sigma_1} X .
\end{equation}
The parameter witnessing failure is a low family of pairs and may
depend on $\kappa$.

\begin{corollary}\label{cor:obstruction}
The class $X$ has none of the following presentations.
\begin{enumerate}
\item A set of tables in $W$ interpreting exactly $X$ and
satisfying the three clauses of Definition~\ref{def:diagram},
with the auxiliary labels $m$ drawn from a single set in $W$
in place of $\omega$. The tables need not be coded by a real.
\item A $\Sigma_1$ formula $\varphi(\alpha,y,p)$ and a single
set $p\in W$ such that, for every ordinal $\alpha$ of $W$,
$B_\alpha$ is the unique $y$ satisfying $\varphi(\alpha,y,p)$
in $W$.
\item An ordinary diagram in a set-generic extension of $W$
whose interpretation has rank segment $B_\alpha$ at every
ground ordinal $\alpha$.
\end{enumerate}
\end{corollary}

\begin{proof}
Let $\mu$ be an infinite cardinal bounding the size of the label
set. The proof of Lemma~\ref{lem:decode} applies to these tables:
a descent still uses countably many positions. In their interpretation
$Y$, all points below rank $d_i$ have representatives on $i+\omega$,
so
\[
               |V_{d_i}^Y|\le\max(\mu,|i|).
\]
For any initial ordinal $\eta>\mu$ and $i<\eta$ it follows that
$i\le d_i<\eta$, since every ordinal below $d_i$ is counted.
Thus the addresses supported in $\eta$ represent precisely
the elements of $V_\eta^Y$. Every finite support in $\eta$ has
a strict upper bound in $\eta$. Conversely, for an element of
rank below $\eta$, choose $i<\eta$ with $d_i$ above its rank
and move the tail of its address to positions just after $i$. The same-table rule gives
$V_\eta^Y\prec Y$, without a regularity assumption on $\eta$.
Taking a measurable $\eta>\mu$ contradicts \eqref{eq:fail} if
$Y=X$.

For the second assertion, suppose that $\varphi$ and $p$ present
the segments as stated. Since $X$ is their union and for each
$\alpha$ the formula picks out only $B_\alpha$, we have
\[
          x\in X\quad\longleftrightarrow\quad
          \exists\alpha\in\Ord\ \exists y\
                         (\varphi(\alpha,y,p)\land x\in y).
\]
This is $\Sigma_1$. Choose a Woodin cardinal $\kappa$ in $W$
above $\rank(p)$. It is inaccessible, so \eqref{eq:low} gives
$B_\kappa\prec_{\Sigma_1}X$, contradicting \eqref{eq:fail}.

Finally, set forcing preserves ordinals. If a diagram in the
extension recovered every $B_\alpha$, its interpretation would
have exactly the old domain $X$. Indeed, every element of
either domain lies in a segment at some ground ordinal.
Viewed from outside the two models, this is the same set
structure $(X,\in)$ in both cases. Its answer to the fixed
sentence $\Psi_E$ is still negative, whereas
Theorem~\ref{thm:A} in the extension gives a positive one.
\end{proof}

In the last assertion the sets $B_\alpha$ are fixed before
forcing. The proof does not require evaluating the definition
\eqref{eq:recover} anew in the extension.

\appendix
\section{Two preservation facts}\label{app:local}

We work in $\ZFC$. In Sections~\ref{sec:delay} and~\ref{sec:coding}
we verify closure of a product tail in the ground model.
Lemma~\ref{lem:tail} rules out new short sequences of ordinals
over the extension by the first factor. For an inaccessible
$\rho$ below the closure bound, this gives agreement through
$V_{\rho+1}$.
Lemma~\ref{lem:local} explains why that agreement suffices to
compare Woodinness.

\begin{lemma}\label{lem:tail}
Suppose $\tau$ is regular, $|L|<\tau$ and $T$ is $<\tau$-closed.
In the product $L\times T$, the second factor adds no sequence
of ordinals of length less than $\tau$ over the extension by
the first. In particular, if $\rho<\tau$ is inaccessible in the
first extension, the second factor preserves $V_{\rho+1}$.
\end{lemma}

\begin{proof}
Fix a name for a sequence of length $\nu<\tau$ below a condition
$(p,q)$. In the ground model enumerate all pairs $(i,p')$ with $i<\nu$
and $p'\le p$. Starting at $q$, strengthen the tail condition
at each step so that together with some extension of $p'$ it
decides entry $i$. Take lower bounds at limits and at the end.
There are fewer than $\tau$ steps. Let $q^*$ be the final tail
condition. For each $i<\nu$, the conditions $p''\le p$ such
that $(p'',q^*)$ decides entry $i$ are dense below $p$. Indeed,
for any $p'\le p$ the step for $(i,p')$ supplied such an
extension of $p'$. Thus an $L$-name gives the sequence below
$(p,q^*)$. Such conditions are dense. For the last assertion, in the first extension choose an
enumeration of $V_\alpha$ of length at most $\rho$ for each
$\alpha\le\rho$. Any new subset of such a level would give
a new binary sequence of length at most $\rho$. Induction on
$\alpha$ now gives agreement through $V_{\rho+1}$.
\end{proof}

\begin{lemma}\label{lem:local}
At an inaccessible cardinal $\rho$, Woodinness is determined by
$V_{\rho+1}$. In particular two transitive universes of $\ZFC$
with this same rank segment agree on Woodinness at $\rho$.
\end{lemma}

\begin{proof}
Use the characterization in \cite[Lemma~10(1)--(3)]{Cody}.
For each $A\subseteq V_\rho$ one needs a $\gamma<\rho$ such
that for every $\gamma<\eta<\rho$ there is an elementary
$j:V\to U$ with transitive target, critical point $\gamma$,
$V_\eta\subseteq U$, $j(\gamma)>\eta$ and
$j(A)\cap V_\eta=A\cap V_\eta$. It suffices to test limit
$\eta>\gamma+\omega$, cofinally in $\rho$. We describe the
set tests explicitly to avoid transferring a class embedding
between universes.

\smallskip\noindent\emph{The tests.}
Fix $\gamma,\eta$, with $\gamma$ an uncountable cardinal.
For each finite $a\subseteq V_\eta$ take an ultrafilter $E_a$
on the set of functions $a\to V_\gamma$, coherent under restriction
from larger finite sets. Require that for every sequence
$(a_n,D_n:n<\omega)$ with $D_n\in E_{a_n}$ there be an assignment
on $\bigcup_n a_n$ into $V_\gamma$ whose restriction to each
$a_n$ is in $D_n$.

For a support $a$ let $f$ have domain $({}^a V_\gamma)$.
Compare pairs $[a,f]$ by equality and membership on a measure-one
set after pulling the functions back to the union of their
supports. Write $p_x$ for the class of the coordinate projection
at $x\in V_\eta$, and $\widehat z$ for a constant. We impose three further tests, all of which make sense before
we know that the ultrapower is well-founded.
\begin{enumerate}
\item On the $p_x$ equality and membership are exactly equality
and membership on $V_\eta$. Whenever $[a,f]\in p_x$ and $f$
takes values in $V_\gamma$, require $[a,f]=p_y$ for some $y\in x$.
\item For every $\zeta<\gamma$ require $p_\zeta=\widehat\zeta$,
and for every $\zeta<\eta$ require $p_\zeta\in\widehat\gamma$.
\item For $x\in V_\eta$ require $p_x\in\widehat A$ exactly
when $x\in A$. The left side just tests whether
$\{u:u(x)\in A\}$ belongs to $E_{\{x\}}$.
\end{enumerate}
For fixed $\eta$ the filters, projections and $V_\gamma$-valued
functions in the first test all have rank below $\rho$. So do
the countable problems and assignments, by regularity of $\rho$.
In the last test we use membership in $A$, without forming a
function with constant value $A$ in the rank segment. Thus for
each $A\in V_{\rho+1}$ the existence of one $\gamma$ admitting
systems at cofinally many such $\eta$ can be tested there.

\smallskip\noindent\emph{Obtaining the system.}
Start with strength for $A$ past $\eta+\omega+2$ and put
\[
 D\in E_a\quad\Longleftrightarrow\quad
       \{(j(x),x):x\in a\}\in j(D).
\]
The displayed assignment has domain $j(a)$, since $a$ is finite.
Coherence follows by restriction. For countably many requirements
the corresponding assignments agree. Their union is in $U$:
the sequence $(a_n:n<\omega)$ of finite seed sets belongs to
$U$ by the extra strength. Fix in the ground a listing of each
$a_n$ without repetitions. This sequence of listings is also in
$U$, as is its $j$-image. Since $j$ fixes $\omega$ pointwise,
the entry at each pair of indices in the image is $j(x)$ for
the corresponding original entry $x$. Matching the two listings
in $U$ gives the assignments $j(x)\mapsto x$ and their union.
In $U$ this union satisfies the $j$-image of every requirement
in the sequence. By elementarity there is a simultaneous
assignment in the ground model. Evaluation of each $j(f)$ at the
displayed assignment sends $p_x$ to $x$ and constants to their
$j$-images. By the definition of $E_a$, this evaluation preserves
and reflects equality and membership on joint supports. In
particular a predecessor of $p_x$ evaluates to some $y\in x$
and hence equals $p_y$. The trace test follows from the choice
of $j$ for $A$.

\smallskip\noindent\emph{Recovering strength.}
Form the direct limit ultrapower using arbitrary set-valued
functions on the indicated domains. Represent each equivalence
class by the set of its representatives of least rank. Coherence gives the usual
\L o\'s induction: for an existential formula with finitely many
parameters pass to the union of their supports and choose
witnesses there on the large set where they exist. This uses
choice only for a set of inputs, first bounding the least ranks
of possible witnesses. Membership is set-like, since predecessors
of $[a,f]$ can be represented on finite enlarged supports with
values in $\bigcup\operatorname{ran}(f)\cup\{\varnothing\}$,
by changing values off a large set. An infinite descent would
give countably many measure-one comparisons; one simultaneous
assignment would evaluate them to a membership descent in $V$.
Thus the ultrapower has a transitive collapse and the constant
map induces an elementary embedding $j$.

Below $p_x$ every representative can likewise be changed to take
values in $V_\gamma$, since projection values belong to this
transitive set. The first test therefore lists \emph{all}
predecessors. Induction on rank identifies the collapse of
$p_x$ with $x$, so the transitive target contains $V_\eta$.
The second test fixes every ordinal below $\gamma$ and gives
$j(\gamma)\ge\eta>\gamma$. Thus $\gamma$ is the critical point.
The last test gives $j(A)\cap V_\eta=A\cap V_\eta$.

The test at $\eta$ gives only $j(\gamma)\ge\eta$. Given a
height $\zeta<\rho$, choose a tested limit $\eta$ strictly above
$\zeta$ for the same $\gamma$. Then $j(\gamma)>\zeta$, the
target contains $V_\zeta$, and the trace agreement restricts
to $V_\zeta$. Each universe can therefore recover strength from
the common tests~in~$V_{\rho+1}$.
\end{proof}

\section{Symmetric names over the intermediate ground}\label{app:sym}

We verify the model assertions in Lemma~\ref{lem:sym}. All names
in this appendix are formed in $M$ for the forcing $P$ of
Section~\ref{sec:delay}. The group, the set of supports and the
map assigning fixing groups are sets from $H$. In particular,
the definition of $\HS$ inside $M$ does not require a definition
of $H$ there. We use symmetric forcing below to verify $\ZF$ in $Y$.
Proposition~\ref{prop:delay} uses ordinary forcing over a
different ground. The bounded relation $E$ continues to hold
in $D$ for a given solution, whereas the assertion that no
shorter solution exists need not be absolute.

\subsection{The axioms of set theory}
The empty support suffices for every check name and all its
subnames. Hereditary
symmetry gives transitivity, so $M\subseteq Y\subseteq Z$ with
the same ordinals. Write $\Vdash_s$ for the forcing relation on
$\HS$ names. For atomic formulas use ordinary forcing. Conjunction
has its usual clause, and $p\Vdash_s\neg\varphi$ holds precisely
when no $q\le p$ satisfies $q\Vdash_s\varphi$. For an existential
formula require that the conditions forcing an instance with
an $\HS$ name be dense below $p$. For each fixed formula this
relation is definable in $M$, since quantification over $\HS$ names is first-order
quantification with a definable restriction. It is equivariant
by induction, since conjugation preserves the family of fixing
groups. The truth lemma follows by the same induction. For negation, the conditions forcing the formula or its negation
are dense. If $p\in F$ forces an existential formula, then
conditions forcing an instance are dense below $p$, so $F$
meets this set. Conversely, an actual witness has a name, and
the induction hypothesis gives a condition in $F$ forcing the
instance.

The usual names for pairs and unions are hereditarily symmetric,
using finite unions of supports. Infinity holds by the check name
for $\omega$. For separation from $\sigma_F$ take pairs $(\nu,q)$
with $(\nu,p)\in\sigma$, $q\le p$, and $q$ forcing the defining
formula of $\nu$ with the given parameters. The union of the
supports of $\sigma$ and the parameters suffices. Extensionality
and foundation follow from transitivity.

To verify the power set axiom, fix $\sigma,\tau\in\HS$ and
consider the name
\[
 \{(\nu,q):\exists p\ ((\nu,p)\in\sigma,\ q\le p,\
                              q\Vdash_s\nu\in\tau)\}.
\]
It evaluates to $\sigma_F\cap\tau_F$ and is fixed by the common
fixing group of the two names. Thus every subset in $Y$ of
$\sigma_F$ has a name in a fixed set, the power set in $M$ of
$\operatorname{dom}(\sigma)\times P$. Collect all hereditary
names there paired with the conditions forcing them to be
subsets of $\sigma$. By equivariance the resulting name is
supported by the support of $\sigma$ alone.

For replacement fix a formula functional in $Y$ on $\sigma_F$,
with named parameters. For every $\nu\in\operatorname{dom}(\sigma)$
and $q\in P$, if some hereditary name is forced by $q$ to be an
output for $\nu$, record the least possible rank of such a name.
Replacement in $M$ gives a strict bound on these ranks. Collect
all hereditary output names below the bound paired with conditions
forcing both membership of the input in $\sigma$ and the specified
output relation for some such $\nu$. A fixing group for $\sigma$
and the parameters preserves the collection. For an actual input,
the truth lemma and directedness give a common condition in $F$
forcing the membership and an output instance. The same condition forces a name below the bound to be an
output for this input. Functionality in $Y$ ensures that the
two names have the same value. The converse follows from the
truth lemma. This proves replacement without choosing a name
for each input simultaneously.

\subsection{Countable sequences and the height cut}
By Lemma~\ref{lem:protect}, $M$ and $Z$ have the same reals and
sets of reals. This gives $\AD$ in $Y$. To transfer $\DC$ we
show that any countable sequence in $Z$ of elements of $Y$
belongs to $Y$.

We need a set of names from which to choose representatives
for the terms of the sequence. The same construction at height
$\Lambda$ will give a set of names for all members of $X$.
Form in $M$ the sets
\[
 \mathcal H_0=\varnothing,\qquad
 \mathcal H_{\alpha+1}=\{\sigma\subseteq\mathcal H_\alpha\times P:
                                   \sigma\text{ is symmetric}\},
 \qquad
 \mathcal H_\lambda=\bigcup_{\alpha<\lambda}\mathcal H_\alpha
\]
at successor and limit stages, respectively. All these names
are hereditary and each level is invariant under $\Gamma$.
Their values at level $\alpha$ are exactly $V_\alpha^Y$. For
the nontrivial successor inclusion, let $\tau_F\subseteq V_\alpha^Y$
with $\tau\in\HS$. Take all pairs $(\nu,q)$ with
$\nu\in\mathcal H_\alpha$ and $q\Vdash_s\nu\in\tau$. The support
of $\tau$ works. The induction hypothesis and truth lemma give
exactly $\tau_F$. In particular $\mathcal H_\Lambda\in M\subseteq
H[g]$, and evaluating this set of names in $D$ gives $X\in D$.

For the given sequence choose a level above the ranks of all its
values. In $Z$ use $\DC$ to choose a name for each term from that
level together with a support. This is a choice from a set: the
name-support relation at the level is a set in $M$, and evaluation
uses $F$. Lemma~\ref{lem:protect} puts the resulting sequence of
pairs in $M$, hence in $H[g]$.

The second coordinates of these pairs give a sequence of
supports in $H[g]$. We need a single support in $H$ covering
every term. In $H$ take a $J$-name for
the sequence and fix a condition in $g$ forcing that every term
belongs to the ground set of supports. For each $n<\omega$,
collect the possible values of the $n$th term decided by extensions
of this condition. There are at most $|J|^H$ possibilities for
each $n$, since a condition decides at most one value. For each
$\xi$ take the union of the $\xi$th entries of all these possible
supports over all $n$. In $H$ this union has size less than
$\lambda_\xi$, since $\lambda_\xi$ is regular and exceeds
$|J|^H$. These unions form the required support. Its fixing group fixes
all the listed columns and permits no extra flips on their rows.
It therefore fixes every chosen name. In $M$ use the sequence
of pairs just recovered to form the name for the graph of the
sequence, pairing each check name for $n$ with the chosen name
at $n$. The common support fixes this name and its subnames are
hereditarily symmetric. Thus the original sequence belongs to $Y$.
For a serial relation on a nonempty set in $Y$, take a chain
in $Z$. Its terms are in $Y$ by transitivity, so the chain is
in $Y$ as well. This proves $\DC$.

\Needspace{11\baselineskip}
\section*{AI disclosure}
This work was developed overwhelmingly by GPT-6.3 Astra under the author's
direction and supervision.

\bibliographystyle{amsplain}
\bibliography{references}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}
\begin{thebibliography}{10}

\bibitem{Cody}
Brent Cody, \emph{Easton's theorem in the presence of {Woodin} cardinals},
  Arch. Math. Logic \textbf{52} (2013), no.~5--6, 569--591, Lemma numbering
  follows the author's manuscript of 27 July 2012.

\bibitem{HW}
Joel~David Hamkins and W.~Hugh Woodin, \emph{Small forcing creates neither
  strong nor {Woodin} cardinals}, Proc. Amer. Math. Soc. \textbf{128} (2000),
  no.~10, 3025--3029.

\bibitem{IT}
Daisuke Ikegami and Nam Trang, \emph{Preservation of {AD} via forcings}, Israel
  J. Math. \textbf{269} (2025), no.~2, 947--974, Numbering as in the
  \href{https://sites.cos.unt.edu/~ntrang/AD_forcings.pdf}{authors'
  manuscript}.

\bibitem{Kan}
Akihiro Kanamori, \emph{The higher infinite: Large cardinals in set theory from
  their beginnings}, 2nd ed., Springer Monographs in Mathematics, Springer,
  Berlin, 2003, First softcover printing, 2009.

\bibitem{Kar}
Asaf Karagila, \emph{Iterating symmetric extensions}, J. Symbolic Logic
  \textbf{84} (2019), no.~1, 123--159.

\bibitem{KW}
Peter Koellner and W.~Hugh Woodin, \emph{Large cardinals from determinacy},
  Handbook of Set Theory (Matthew Foreman and Akihiro Kanamori, eds.),
  Springer, Dordrecht, 2010, Numbering as in the
  \href{https://bpb-us-e1.wpmucdn.com/websites.harvard.edu/dist/f/94/files/2022/07/LCFD.pdf}{authors'
  manuscript}, pp.~1951--2119.

\bibitem{Embeddings}
Rui Lv, \emph{Canonical embeddings and projective complexity at the second
  uncountable level under determinacy},
  \href{https://hexagonmath.org/2701.01632v1}{hexagon:2701.01632}, 2027.

\bibitem{Spectra}
\bysame, \emph{{$\Sigma_2$} theory spectra and uniformly definable reals in
  models of determinacy},
  \href{https://hexagonmath.org/2701.00294v1}{hexagon:2701.00294}, 2027.

\bibitem{Witnesses}
\bysame, \emph{Uniform definability and common witnesses in models of
  determinacy}, Manuscript of 3 January, hexagon:2701.02137, 2027.

\bibitem{Mos}
Yiannis~N. Moschovakis, \emph{Descriptive set theory}, 2nd ed., Mathematical
  Surveys and Monographs, vol. 155, American Mathematical Society, Providence,
  RI, 2009.

\bibitem{Reitz}
Jonas Reitz, \emph{The ground axiom}, J. Symbolic Logic \textbf{72} (2007),
  no.~4, 1299--1317.

\end{thebibliography}
\end{document}